\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Planar Ising and perfect-matching polynomials need n\textasciicircum(9/8) operations},pdfauthor={Yan Ru Pei},pdfkeywords={algebraic complexity, Ising model, Edwards-Anderson model, perfect matchings, planar graphs, matrix multiplication exponent, VNP}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{inp}[lemma]{Input}
\theoremstyle{definition}

\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\Fb}{\overline{F}}
\newcommand{\Even}{\operatorname{Even}}
\newcommand{\Odd}{\operatorname{Odd}}
\newcommand{\Cut}{\operatorname{Cut}}
\newcommand{\PM}{\operatorname{pm}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\mus}{\mu^*}
\newcommand{\eps}{\varepsilon}
\newcommand{\VF}{\mathrm{VF}}
\newcommand{\VBP}{\mathrm{VBP}}
\newcommand{\VP}{\mathrm{VP}}
\newcommand{\VNP}{\mathrm{VNP}}
\newcommand{\td}{\operatorname{td}}
\newcommand{\pw}{\operatorname{pw}}
\newcommand{\tw}{\operatorname{tw}}

\title{Planar Ising and perfect-matching polynomials need $n^{9/8}$ operations}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 26, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24574792}{DOI 10.5281/zenodo.24574792}}}

\begin{document}
\maketitle

\begin{abstract}
We prove that the zero-field Ising (equivalently, Edwards--Anderson) partition function of the $L\times M$ box of $\Z^2$, as a polynomial with one variable per bond, needs at least $c\,LM^{5/4}$ nonscalar multiplications and divisions in every formal arithmetic circuit over a field of characteristic zero ($2\le M\le L$, $c=1/(12\cdot106^{9/4})$), and has formal circuits of size $O_\eps(LM^{5/4+\eps})$ for every $\eps>0$. On the $n$-site square box the complexity is $n^{9/8\pm o(1)}$, so nested-dissection Pfaffian evaluation is optimal up to $n^{o(1)}$ in this model; the same holds for the cut (low-temperature) form. The perfect-matching polynomials of Curticapean and Wang's planar grid graphs on $n=54m^2+18m$ vertices need at least $m^{9/4}/6\ge n^{9/8}/(6\cdot72^{9/8})$ nonscalar operations. The proofs combine Curticapean and Wang's planar expression of determinants, the exponent $\omega=9/4$ and its spectral point from OpenAI's November 2026 manuscripts, a planarity-preserving dimer-to-Ising projection with rational constants, and a lower-bound argument that tolerates divisions. In characteristic zero we also prove a dimension trichotomy: the Ising polynomial has polynomial-size formulas on graphs of bounded pathwidth; on boxes of $\Z^2$ it is VBP-complete under p-projections and needs formulas of size $n^{\Omega(\log\log n)}$; on boxes of $\Z^3$, of the two-layer slab, and of every lattice family with polynomial-size complete-graph minors it is VNP-complete, extending Jerrum's 1981 theorem over $\R$ for the two-layer lattice, and needs circuits of size $\exp(\Omega((\log n)^2/(\log\log n)^2))$. Over every field, the generic $q$-state pairwise spin model on a class of graphs has polynomial-size formulas, branching programs or circuits, uniformly in $q$, exactly when the class has bounded treedepth, pathwidth or treewidth. All results concern formal polynomials and say nothing about spin-glass order, thermodynamics, evaluation at fixed couplings, ground states or sampling; the ferromagnet and the Edwards--Anderson model have the same polynomial.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

For a finite graph $G=(V,E)$ and couplings $J_e$, the zero-field Ising partition function at inverse temperature $\beta$ is
\begin{equation}\label{eq:ising}
\sum_{\sigma\in\{\pm1\}^V}\prod_{uv\in E}e^{\beta J_{uv}\sigma_u\sigma_v}
=2^{|V|}\prod_{e}\cosh(\beta J_e)\cdot\Even_G(\tanh\beta J_e)
=\prod_e e^{\beta J_e}\cdot\Cut_G(e^{-2\beta J_e}),
\end{equation}
where $\Even_G(t)=\sum_F\prod_{e\in F}t_e$ runs over the edge sets $F$ in which every vertex has even degree, and $\Cut_G(x)=\sum_{S\subseteq V}\prod_{e\in\delta(S)}x_e$. The Edwards--Anderson (EA) spin glass uses random couplings, but all information about the couplings and the temperature enters only through the values substituted for the variables. We study $\Even_G$ and $\Cut_G$ as formal polynomials with one independent variable per bond and ask how many arithmetic operations they require, as a function of the geometry of $G$. For planar $G$ the Pfaffian method of Kasteleyn, Temperley and Fisher \cite{kasteleyn61,tf61,fisher61,kasteleyn63,kasteleyn67,fisher66} gives polynomially many operations, and nested dissection \cite{george73,lrt79} reduces the cost of a planar Pfaffian to $\tilde O(n^{\omega/2})$ arithmetic operations \cite{yuster08} (see \cite[p.~2]{cw}). Write $\Lambda_{L,M}$ for the box of $\Z^2$ with $L$ columns and $M$ rows, $\Lambda_L=\Lambda_{L,L}$, $Z_{L,M}=\Even_{\Lambda_{L,M}}$ and $C_{L,M}=\Cut_{\Lambda_{L,M}}$. The model of computation and the count $\mus$ of nonscalar gates are defined in Section~\ref{sec:models}.

\begin{theorem}[Planar Ising polynomial]\label{thm:ising}
Let $F$ be a field of characteristic $0$ and $2\le M\le L$.
\begin{itemize}
\item[(a)] Every formal circuit over $F$ computing $Z_{L,M}$ has
\[
\mus\ \ge\ \tfrac16\max\Bigl\{\lfloor L/2\rfloor,\ \lfloor L/M\rfloor\cdot\lfloor (M-5)/48\rfloor^{9/4}\Bigr\}\ \ge\ c\,L\,M^{5/4},\qquad c=\frac1{12\cdot106^{9/4}}.
\]
\item[(b)] For every $\eps>0$ there is $C_{F,\eps}$ such that $Z_{L,M}$ has a formal circuit over $F$ of size at most $C_{F,\eps}\,L\,M^{5/4+\eps}$.
\item[(c)] For $3\le M\le L$, the bound of (a) holds for $C_{L,M}$ with $(L,M)$ replaced by $(L-1,M-1)$ on the right-hand side, and (b) holds for $C_{L,M}$ with another constant.
\end{itemize}
In particular, on the square box with $n=L^2$ sites, every formal circuit for $Z_L$ has at least $c\,n^{9/8}$ nonscalar gates, and $Z_L$ has formal circuits of size $n^{9/8+o(1)}$; the same holds for $C_L$ with another constant $c$.
\end{theorem}

The lower bound uses the planar expression of determinants by Curticapean and Wang \cite[Thm.~3]{cw}. Their graphs give the second result.

\begin{theorem}[Planar perfect matchings]\label{thm:pm}
Let $F$ be a field of characteristic $0$. For every $m\ge1$ there is a planar graph $G_m$ of maximum degree $3$, a subgraph of the square lattice $\Z^2$, with $n_m=54m^2+18m$ vertices, such that every formal circuit over $F$ computing the perfect-matching polynomial of $G_m$, with one independent variable per edge, has
\[
\mus\ \ge\ m^{9/4}/6\ \ge\ c'\,n_m^{9/8},\qquad c'=\frac1{6\cdot 72^{9/8}}.
\]
The graph $G_m$ is the graph $G_X$ of \cite[Thm.~3]{cw} for the $3m\times3m$ matrix $X=M_m$ of \eqref{eq:blockmatrix}.
\end{theorem}

Curticapean and Wang ask whether the FKT algorithm is optimal \cite[p.~2]{cw}. Their Theorem~1 states that no algorithm computes planar perfect-matching polynomials with $O(n^{\omega/2-\eps})$ arithmetic operations, where $\omega$ is the determinant exponent, which equals the matrix multiplication exponent in standard algebraic models \cite[pp.~2, 5--6]{cw}. They also observe that an $\Omega(n^{1+\eps})$ lower bound for this problem would imply $\omega>2$, and that ``Such a lower bound however appears to be out of reach'' \cite[p.~2]{cw}, even conditionally on standard fine-grained hypotheses. Since OpenAI proved $\omega=9/4$ over every field in formal circuits \cite[Thm.~1.1]{oai379g}, their Theorem~1 now points to the exponent $9/8$. Theorem~\ref{thm:pm} states this in the formal-circuit model with divisions, for a fixed family of polynomials with an independent variable on every edge, with an explicit constant and without a loss of $n^\eps$; the proof has to handle divisions (Remark~\ref{rem:naive}). Theorem~\ref{thm:ising} transfers the bound to the Ising polynomial of the box and adds the matching upper bound.

Our third result places the Ising polynomial in Valiant's hierarchy \cite{valiant79} according to dimension. A \emph{lattice family} is a sequence of graphs $B_1\subseteq B_2\subseteq\cdots$ for which there are constants $C,a,b$ with $|V(B_\ell)|\le C\ell^a$ and with the complete graph $K_N$ a minor of $B_\ell$ whenever $\ell\ge CN^b$. Boxes of $\Z^d$ for $d\ge3$ and of the two-layer slab $\Z^2\times\{0,1\}$ are lattice families with $b=2$ (Lemma~\ref{lem:twolayer}). The models (formulas, algebraic branching programs (ABPs), circuits, all division-free) and degree-component border size are those of \cite[\S2]{oai379c}, recalled in Section~\ref{sec:models}.

\begin{theorem}[Dimension trichotomy]\label{thm:trich}
Let $F$ be a field of characteristic $0$, and let $P_G$ denote $\Even_G$ or $\Cut_G$.
\begin{itemize}
\item[(i)] (Bounded pathwidth; every field.) If $G$ has $n$ vertices, $m$ edges and a path decomposition of width $k$, then $P_G$ has an ABP of size at most $4N\cdot2^{k+1}$ and a formula of size at most $2^{k+3}N^{k+2}$, where $N=2n+m$. In particular, for each fixed $w$, the polynomials of the $L\times w$ strips form a family in $\VF$.
\item[(ii)] (Boxes of $\Z^2$.) For every $m\ge1$, the generic determinant $\det_m$ is a p-projection of $\Even_{\Lambda_L}$ with $L=200m+3$ and of $\Cut_{\Lambda_{L+1}}$. The families $(\Even_{\Lambda_L})_L$ and $(\Cut_{\Lambda_L})_L$ are $\VBP$-complete under p-projections. There are $c>0$ and $L_0$ such that for $L\ge L_0$ the formula size of $P_{\Lambda_L}$, and even its border formula size, is at least $n^{c\log\log n}$, $n=L^2$.
\item[(iii)] (Non-planar lattices.) Let $(B_\ell)$ be a lattice family and $n=|V(B_\ell)|$. Then $(P_{B_\ell})_\ell$ is $\VNP$-complete under p-projections; the permanent $\Per_m$ is a p-projection of $\Even$ on the $(66m^2+9)\times(66m^2+9)\times2$ box. There are $c,c'>0$, depending only on the constants of the family, and $n_0$ such that for $n\ge n_0$: the circuit size of $P_{B_\ell}$, and even its border circuit size, is at least $\exp(c(\log n)^2/(\log\log n)^2)$; and every matrix $A$ of affine forms in the bond variables with $P_{B_\ell}=\det A$ or $P_{B_\ell}=\Pf A$ has order at least $\exp(c'(\log n)^2/(\log\log n)^2)$.
\end{itemize}
\end{theorem}

Our last result concerns the generic pairwise spin model
\begin{equation}\label{eq:spinmodel}
Z_{G,q}(X)=\sum_{\sigma\in[q]^V}\prod_{uv\in E}X_{uv}[\sigma_u,\sigma_v],
\end{equation}
with an independent $q\times q$ matrix of variables on each edge (each edge oriented once). The Ising, Potts and EA polynomials are specializations of $Z_{G,2}$ and $Z_{G,q}$ with structured matrices.

\begin{theorem}[Generic pairwise spin models]\label{thm:pairwise}
Fix a field $F$ and a class $\mathcal G$ of finite simple graphs. In each row of the table below, a single polynomial $p$ bounds the size of $Z_{G,q}$ by $p(|V(G)|+q)$ for all $G\in\mathcal G$ and all integers $q\ge2$ if and only if the indicated parameter is bounded on $\mathcal G$:
\begin{center}
\begin{tabular}{ll}
\toprule
model & parameter\\
\midrule
formulas & treedepth $\td$\\
ABPs & pathwidth $\pw$\\
circuits & treewidth $\tw$\\
\bottomrule
\end{tabular}
\end{center}
In each row the necessity holds already for degree-component border size. For a sequence $G_n$ with $|V(G_n)|\le n^{O(1)}$, the family $(Z_{G_n,n})$ has polynomial size in the model if and only if the parameter is bounded along the sequence.
\end{theorem}

\paragraph{Why these statements.} Theorem~\ref{thm:ising} answers, in the formal-circuit model, the optimality question for Pfaffian algorithms on the most studied planar instance: on the square lattice the nested-dissection exponent $\omega/2=9/8$ cannot be improved, and for strips $L\times M$ the cost $L M^{\omega-1}$ of strip dissection is also optimal. Theorem~\ref{thm:trich} is an algebraic form of the planar/non-planar divide that Barahona \cite{barahona82} and Istrail \cite{istrail00} established for the computational complexity of Ising partition functions: planar boxes are determinant-like (VBP-complete, with polynomial ABPs but no polynomial formulas), while every lattice with polynomial-size complete minors is permanent-like, and by OpenAI's circuit lower bound for sparse permanents \cite{oai379d} these lattices need superpolynomial circuits unconditionally.

\paragraph{Scope.} All statements concern formal polynomials with one independent variable per bond (or per matrix entry in Theorem~\ref{thm:pairwise}), and their sizes as formal computations. They say nothing about spin-glass order, thermodynamics, evaluation at fixed numerical couplings, ground states or sampling. The sign pattern of the couplings and the temperature enter only through substituted values, so the two-dimensional ferromagnet and the two-dimensional EA model have literally the same polynomial and the same complexity, and likewise in three dimensions. The jump between Theorem~\ref{thm:trich}(ii) and (iii) tracks planarity; it has no bearing on the lower critical dimension of spin glasses. Even numerically, planar zero-field partition functions can be evaluated in polynomial time at every $\beta$.

\paragraph{Credits.} The planar lower bounds rest on Curticapean and Wang's expression of the $m\times m$ determinant as the perfect-matching polynomial of a planar grid graph with $O(m^2)$ vertices \cite[Thm.~3]{cw}, and on the exponent $\omega=9/4$ with a spectral point that is additive on direct sums \cite[Thm.~1.1, Cor.~11.1]{oai379g}; the $9/4$ upper bound used in Theorem~\ref{thm:ising}(b) is due to Amanov, van den Berg and Zuiddam over every field \cite{avdbz} (see \cite[pp.~1, 9]{oai379g}). Section~\ref{sec:engine} combines Baur and Strassen's reverse mode \cite{bs83}, Bini's approximate rank \cite{bini80} and Strassen's spectral points \cite{strassen88}. The Pfaffian method is Kasteleyn's \cite{kasteleyn61,kasteleyn63,kasteleyn67}, and our even-subgraph gadgets are of Fisher's type \cite{fisher66}. In Theorem~\ref{thm:trich}, membership of planar perfect matchings in VBP is due to Flarup, Koiran and Lyaudet \cite[Thm.~9]{fkl}, the projection of skew circuits to determinants to Toda and to Malod and Portier \cite{toda92,mp08}, the VNP-completeness of the permanent to Valiant \cite{valiant79}, and the formula and circuit lower bounds for determinants and sparse permanents to OpenAI \cite[Thm.~1.1]{oai379c}, \cite[Thm.~1.1, Cor.~3.5]{oai379d}. Jerrum proved in his 1981 thesis that the zero-field Ising polynomials of the two-layer lattices $\{0,\dots,n-1\}^2\times\{0,1\}$ are complete over $\R$ under p-projections in the sense of Valiant's theory \cite[Thm.~3.9]{jerrum81}, passing from perfect matchings to Ising polynomials through vertex gadgets with real constants \cite[Lemmas~3.5--3.7, Thm.~3.8]{jerrum81}; he also proved completeness over $\R$ of the monomer--dimer polynomials of square grids \cite[Thm.~3.3]{jerrum81}. Theorem~\ref{thm:trich}(iii) therefore extends a classical completeness theorem; it adds validity over every field of characteristic $0$ (rational constants), $\Z^3$ and general lattice families, the cut form, and the unconditional quantitative bounds that \cite{oai379d} makes possible. Theorem~\ref{thm:pairwise} is a near-corollary of OpenAI's classification of state sums with generic vertex tables \cite[Thm.~7.1]{oai379c}; Dwivedi, Pago and Seppelt \cite[Thm.~8.8]{dps} and Komarath, Pandey and Rahul \cite[Thms.~4--6]{kpr} proved related completeness and monotone results (Remark~\ref{rem:pairwise}). Our contributions are the division-safe engine (Proposition~\ref{prop:engine}), the planarity-preserving dimer-to-Ising projection with rational constants (Lemma~\ref{lem:strict}), the formal-model nested dissection with certified pivots (Proposition~\ref{prop:nd}), the explicit drawings, the strip bounds, and the assembly. None of these steps is deep; the point is that the pieces fit together with constant overhead, as the exponent $9/8$ requires.

\paragraph{Organization.} Sections~\ref{sec:models}--\ref{sec:relations} fix the models, imported results and elementary identities; Sections~\ref{sec:engine}--\ref{sec:planar} prove Theorems~\ref{thm:ising} and~\ref{thm:pm}, Sections~\ref{sec:trich}--\ref{sec:pairwise} Theorems~\ref{thm:trich} and~\ref{thm:pairwise}; Appendix~\ref{app:drawings} gives the explicit drawings and Appendix~\ref{app:checks} the computer checks.

\section{Models and imported results}\label{sec:models}

\paragraph{Graph polynomials.} Graphs are finite and loopless and may have parallel edges. For $G=(V,E)$ with edge variables $t=(t_e)$ let $\Even_G(t)$ and $\Odd_G(t)$ sum $\prod_{e\in F}t_e$ over the edge sets $F$ in which every vertex has even, respectively odd, degree; let $\PM_G(w)=\sum_{M}\prod_{e\in M}w_e$ over perfect matchings; and let $\Cut_G(x)=\sum_{S\subseteq V}\prod_{e\in\delta(S)}x_e$. Isolated vertices contribute a factor $1$ to $\Even_G$ and $2$ to $\Cut_G$. A polynomial $f(x)$ is a \emph{p-projection} of $g$ if $f(x)=g(\pi(x))$, where $\pi$ sends each variable of $g$ to a variable $x_i$ or to a constant \cite{valiant79}; an \emph{affine projection} allows affine forms.

\paragraph{Formal circuits with divisions.} For Theorems~\ref{thm:ising} and~\ref{thm:pm} we use the model of \cite[\S1, p.~1]{oai379g}: inputs are independent variables, constants lie in $F$, gates add, subtract, multiply, or divide by a nonzero rational function, and the output must equal the target as an identity of rational functions. Size is the number of gates. Following \cite[Lemma~2.4]{oai379g}, $\mus(C)$ counts a multiplication gate when both inputs are nonconstant and a division gate when its divisor is nonconstant; $\mus(C)$ is at most the size. Replacing every gate whose value lies in $F$ by a constant input changes no value and does not increase $\mus$, so we assume that a gate is constant exactly when its value is in $F$.

\paragraph{Division-free models.} For Theorems~\ref{thm:trich} and~\ref{thm:pairwise} we use the models of \cite[\S2, pp.~4--5]{oai379c}. A circuit has binary addition, subtraction and multiplication gates, its size is the number of operation gates, and variables and scalars are free. A formula is a circuit whose gates form a tree, with an arbitrary affine form free at each leaf. An ABP is a directed acyclic graph with affine edge labels, of size the number of vertices plus edges. For $f$ homogeneous of degree $D$, its \emph{degree-component border size} in a model is the least $s$ such that the coefficient vector of $f$ lies in the Zariski closure over $\Fb$ of the degree-$D$ components of outputs of size-$s$ computations \cite[p.~5]{oai379c}. The (ordinary) \emph{border size} of $f$ is the least $s$ such that $f$ lies in the Zariski closure of the outputs of size-$s$ computations; the degree-component border size is at most the border size, which is at most the size. The classes $\VF\subseteq\VBP\subseteq\VP\subseteq\VNP$ and completeness under p-projections are as in \cite{valiant79,oai379c}.

\paragraph{Imported results.} We use the following statements, restated in our notation. $T_{a,b,c}$ denotes the tensor of the bilinear map multiplying an $a\times b$ by a $b\times c$ matrix, $T_s=T_{s,s,s}$, and $\langle k\rangle=\sum_{i\le k}e_i\otimes e_i\otimes e_i$.

\begin{inp}[{\cite[Thm.~1.1 and p.~1; Lemma~2.4, p.~8]{oai379g}}]\label{inp:omega}
Over every field $F$ the exponent of square matrix multiplication in formal circuits is $9/4$. For every $\eps>0$ two $n\times n$ matrices can be multiplied by formal circuits of size $O_{F,\eps}(n^{9/4+\eps})$; this upper bound is due to Amanov, van den Berg and Zuiddam over every field \cite{avdbz}. If a formal circuit multiplying $s\times s$ matrices over $F$ uses $q$ nonscalar gates, then $\rk_F(T_s)\le 2q$.
\end{inp}

\begin{inp}[{\cite[\S3.1, p.~11; Cor.~11.1, p.~43]{oai379g}}]\label{inp:spectral}
A \emph{spectral point} is a map $\varphi$ from three-party tensors over $F$ to $\R_{\ge0}$ that is monotone under restriction (if $T=(A\otimes B\otimes C)U$ for linear maps $A,B,C$, then $\varphi(T)\le\varphi(U)$), satisfies $\varphi(0)=0$ and $\varphi(\langle1\rangle)=1$, and is additive on direct sums and multiplicative on tensor products. For every field $F$ there is a spectral point $\varphi^*$ with $\varphi^*(T_{a,b,c})=(abc)^{3/4}$ for all positive integers $a,b,c$.
\end{inp}

Additivity gives $\varphi^*(\langle k\rangle)=k$, and $\varphi^*(\kappa T)=\varphi^*(T)$ for $\kappa\in F^\times$ since $T$ and $\kappa T$ are restrictions of each other.

\begin{inp}[{\cite[Thm.~3, p.~3; construction \S3, pp.~6--9]{cw}}]\label{inp:cw}
For every $m$ and every $m\times m$ matrix $X=(x_{ij})$ of indeterminates there is a planar graph $G_X$, a subgraph of the $3m\times5m$ grid, with edge weights in $\{-1,0,1\}\cup\{1-x_{ij}\}$, such that $\det X=\PM(G_X)$ as polynomials. The identity holds over every field \cite[Remark, p.~6]{cw}.
\end{inp}

The construction of $G_X$ is recalled in Appendix~\ref{app:cw}. We use three facts read from it: every vertex has degree at most $3$; the only nonconstant weights are $1-x_{ij}$ on $m^2$ edges $\ell_{ij}T_{ij}$; and $G_X$ minus these $m^2$ edges is connected.

\begin{inp}[{\cite[Thm.~1.1, p.~2]{oai379c}}]\label{inp:formula}
Over every field, $\VF\subsetneq\VBP\subsetneq\VP\subsetneq\VNP$, and the generic determinant $\det_n$ has degree-component border formula size at least $n^{\Omega(\log\log n)}$.
\end{inp}

\begin{inp}[{\cite[Thm.~1.1, p.~1; Cor.~3.5, p.~16]{oai379d}}]\label{inp:perm}
There is an absolute $c_1>0$ such that over every field of characteristic $0$ and for every sufficiently large $N$ there is a bipartite graph $H_N$ with $N+N$ vertices and maximum degree at most $3$ whose permanent, with one independent variable per edge, has degree-component border circuit size at least $\exp(c_1(\log N)^2/(\log\log N)^2)$.
\end{inp}

The permanent of the biadjacency matrix of $H_N$ is $\PM_{H_N}$. The same statements hold in every characteristic other than $2$ \cite{oai379d}; we need only characteristic $0$.

\begin{inp}[{\cite[Thm.~9, p.~13]{fkl}}]\label{inp:fkl}
For every weighted planar graph $G$ on $n$ vertices, $\PM(G)$ is the output of a skew circuit of size $n^{O(1)}$ whose inputs are constants or edge weights.
\end{inp}

\begin{inp}[{\cite{toda92,mp08,kk08,berkowitz84,mv97}, as cited in \cite[p.~3 and footnote~2]{cw}}]\label{inp:vbp}
Every polynomial with a skew circuit of size $s$ is a p-projection of $\det_{s+1}$ \cite{toda92,mp08}; ABPs and skew circuits have polynomially related sizes \cite{kk08}; and $\det_m$ has skew circuits of size $O(m^4)$ \cite{berkowitz84,mv97}.
\end{inp}

\begin{inp}[\cite{valiant79}]\label{inp:per}
Over fields of characteristic $\ne2$, the family $(\Per_m)$ is $\VNP$-complete under p-projections.
\end{inp}

\section{Elementary relations}\label{sec:relations}

\begin{lemma}[Relations]\label{lem:relations}
Let $\mathrm{char}\,F\ne2$ and $n=|V(G)|$.
\begin{itemize}
\item[(R1)] $2^n\Even_G(t)=\sum_{\sigma\in\{\pm1\}^V}\prod_{uv\in E}(1+t_{uv}\sigma_u\sigma_v)$.
\item[(R2)] $\Cut_G(x)=2^n\prod_e\frac{1+x_e}2\cdot\Even_G\bigl(\frac{1-x}{1+x}\bigr)$ and $2^n\Even_G(t)=\prod_e(1+t_e)\cdot\Cut_G\bigl(\frac{1-t}{1+t}\bigr)$, as identities of rational functions.
\item[(R3)] If $G$ is a connected plane graph with dual $G^*$, then $\Cut_G(x)=2\Even_{G^*}(x)$, with $x_e$ on the dual edge $e^*$.
\end{itemize}
\end{lemma}

\begin{proof}
Expanding the product in (R1) gives $\sum_F t^F\sum_\sigma\prod_v\sigma_v^{\deg_F v}=2^n\Even_G(t)$. With $x=(1-t)/(1+t)$ one has $1+t\sigma\sigma'=(1+t)$ if $\sigma=\sigma'$ and $(1+t)x$ otherwise, which gives (R2). For (R3), the sets $\delta(S)$ are exactly the even subgraphs of $G^*$ (the cut space of $G$ is the cycle space of $G^*$), and each arises from two sets $S$ when $G$ is connected.
\end{proof}

\begin{lemma}[Minors]\label{lem:minors}
For a non-loop edge $e$: $\Even_G|_{t_e=0}=\Even_{G-e}$, $\Even_G|_{t_e=1}=\Even_{G/e}$, $\Cut_G|_{x_e=1}=\Cut_{G-e}$, $\Cut_G|_{x_e=0}=\Cut_{G/e}$. Consequently, if $K$ is a minor of $G$ in which no loops arise, then $\Even_K$ is a p-projection of $\Even_G$ (chosen edges carry the variables of $K$, spanning-tree edges of the branch sets get $1$, all other edges $0$), and $\Cut_K=2^{-u}\Cut_G(\pi')$ for a p-projection $\pi'$, where $u$ is the number of vertices outside the branch sets. If $K$ is drawn in $G$ with vertices at vertices and edges as internally disjoint paths, the variable of each edge of $K$ may be put on any one edge of its path and $1$ on the others.
\end{lemma}

\begin{proof}
An even set $F'\subseteq E(G/e)$ lifts uniquely to an even set of $G$ by adding $e$ exactly when an odd number of edges of $F'$ meet one endpoint of $e$. For $\Cut$, $x_e=0$ forces both ends of $e$ to the same side.
\end{proof}

\begin{lemma}[Parity shift]\label{lem:vjoin}
If $J\subseteq E(G)$ has odd degree at every vertex (a $V$-join) and $t_e$ is invertible for $e\in J$, then $\Odd_G(t)=t^J\,\Even_G(\tilde t)$ with $\tilde t_e=t_e^{-1}$ for $e\in J$ and $\tilde t_e=t_e$ otherwise. A $V$-join inside a spanning forest exists if and only if every component has an even number of vertices.
\end{lemma}

\begin{proof}
$F\mapsto F'=F\triangle J$ is a bijection from odd to even edge sets, and $t^F=t^J\prod_{e\in F'\setminus J}t_e\prod_{e\in F'\cap J}t_e^{-1}$. For the second claim, root each tree and take a tree edge exactly when the side away from the root has odd order.
\end{proof}

\section{A lower-bound engine that tolerates divisions}\label{sec:engine}

Throughout this section $F$ has characteristic $0$, $f\in F[t_1,\dots,t_N]$, and $C$ is a formal circuit computing $f$ with $\mus(C)=s$. Write each gate value as a reduced fraction $a_g/b_g$ and let $\Delta=\prod_g b_g\cdot\prod_{g\text{ a division}}a_{\mathrm{div}(g)}$, where $\mathrm{div}(g)$ is the divisor gate. Then $\Delta\ne0$; on $U=\{p\in F^N:\Delta(p)\ne0\}$, which is nonempty, every gate value is regular and every divisor is nonzero. Let $F[p]_\Delta$ be the ring of polynomials in indeterminates $p$ with $\Delta$ inverted.

\begin{remark}[Why substitution is not enough]\label{rem:naive}
The direct route substitutes constants into a circuit for the Ising polynomial to obtain a circuit for a determinant, and then uses Baur--Strassen to obtain a circuit for matrix multiplication. In the division model a substitution such as $t_e=0$ may turn a nonzero divisor into zero, so a projection of a circuit need not be a circuit. Translating to a regular point is the standard remedy; we use one that also yields approximate (border) rank information, which is what the spectral point of Input~\ref{inp:spectral} requires, and which handles direct sums of many blocks at once.
\end{remark}

\begin{lemma}[Reverse mode \cite{bs83}]\label{lem:reverse}
There is a formal circuit $C'$ computing $f$ and all $\partial f/\partial t_e$ with $\mus(C')\le3s$, whose divisions are by values of divisor gates of $C$.
\end{lemma}

\begin{proof}
Keep $C$ and add adjoints $\bar g$ in reverse topological order, with $\bar g_{\mathrm{out}}=1$. A linear gate or a product or quotient with a constant propagates its adjoint linearly. For a nonscalar $g=a\cdot b$ add $\bar g b$ to $\bar a$ and $\bar g a$ to $\bar b$; for a nonscalar $g=a/b$ put $u=\bar g/b$ and add $u$ to $\bar a$ and $-ug$ to $\bar b$. Each nonscalar gate of $C$ creates at most two new ones, and the chain rule gives $\bar t_e=\partial f/\partial t_e$.
\end{proof}

\begin{lemma}[Rank of the third-derivative tensor]\label{lem:rank6}
Let $D^3f(p)$ be the tensor of third partial derivatives $\partial^3f/\partial t_e\partial t_g\partial t_h$ at a point $p$ of indeterminates. There are vectors $a_i,b_i,c_i\in(F[p]_\Delta)^N$, $i\le6s$, with $D^3f(p)=\sum_{i\le6s}a_i\otimes b_i\otimes c_i$.
\end{lemma}

\begin{proof}
Substituting $t=p+\delta$ maps $F[t]_\Delta$ into $F[p]_\Delta[[\delta]]$, because $\Delta(p+\delta)$ has a unit constant term. For a gate value $g$ let $g^{(0)}\in F[p]_\Delta$, $g^{(1)}$ and $g^{(2)}$ be its Taylor components of degree $0,1,2$ in $\delta$. Truncation modulo $(\delta)^3$ is a ring homomorphism, so linear gates act linearly on $(g^{(1)},g^{(2)})$; for $g=ab$, $g^{(2)}=a^{(0)}b^{(2)}+b^{(0)}a^{(2)}+a^{(1)}b^{(1)}$; for $g=a/b$, $g^{(2)}=(a^{(2)}-g^{(0)}b^{(2)}-g^{(1)}b^{(1)})/b^{(0)}$; and a constant factor has vanishing $g^{(1)},g^{(2)}$. By induction over the circuit $C'$ of Lemma~\ref{lem:reverse}, every $g^{(2)}$ lies in the $F[p]_\Delta$-span of at most $3s$ products $\ell_i\ell_i'$ of linear forms in $\delta$ with coefficients in $F[p]_\Delta$, one for each nonscalar gate of $C'$ (note $1/b^{(0)}\in F[p]_\Delta$). Applied to the outputs, $(\partial_ef)^{(2)}(\delta)=\frac12\sum_{g,h}\partial^3_{egh}f(p)\,\delta_g\delta_h=\sum_{i\le3s}c_{e,i}\ell_i(\delta)\ell'_i(\delta)$. Polarizing (characteristic $\ne2$) gives $D^3f(p)=\sum_{i\le3s}\bigl(\sum_ec_{e,i}e_e\bigr)\otimes(\ell_i\otimes\ell'_i+\ell'_i\otimes\ell_i)$, which has $6s$ terms.
\end{proof}

\begin{lemma}[Degeneration along a line]\label{lem:line}
Let $p_0\in F^N$ and let $A,B,C$ be linear maps with $T:=(A\otimes B\otimes C)D^3f(p_0)$. Then for some $K\ge0$ there are polynomial vectors $u_i(\eps),v_i(\eps),w_i(\eps)$ over $F$, $i\le6s$, with $\sum_iu_i\otimes v_i\otimes w_i=\eps^KT+O(\eps^{K+1})$.
\end{lemma}

\begin{proof}
Pick $p_1\in U$ and put $p(\eps)=p_0+\eps(p_1-p_0)$. Since $\Delta(p(\eps))\in F[\eps]$ is nonzero (its value at $\eps=1$ is $\Delta(p_1)$), $p\mapsto p(\eps)$ maps $F[p]_\Delta$ into $F((\eps))$. Lemma~\ref{lem:rank6} gives $T(\eps):=(A\otimes B\otimes C)D^3f(p(\eps))=\sum_{i\le6s}Aa_i\otimes Bb_i\otimes Cc_i$ in $F((\eps))$, where the left side is a polynomial in $\eps$ with $T(0)=T$. Let $\alpha_i,\beta_i,\gamma_i$ be the $\eps$-adic valuations of the nonzero factors, $K=\max(0,-\min_i(\alpha_i+\beta_i+\gamma_i))$, multiply by $\eps^K$ and move all powers of $\eps$ into the first factor. Truncating the resulting power series at degree $K$ leaves the coefficients of $\eps^0,\dots,\eps^K$, namely $0,\dots,0,T$, unchanged.
\end{proof}

\begin{lemma}[Spectral bound]\label{lem:spectral}
In the situation of Lemma~\ref{lem:line}, $\varphi(T)\le6s$ for every spectral point $\varphi$ over $F$.
\end{lemma}

\begin{proof}
Put $r=6s$. Tensoring the approximate identity $N'$ times gives a sum of $r^{N'}$ products of polynomial vectors equal to $\eps^{N'K}T^{\otimes N'}+O(\eps^{N'K+1})$; the coefficient of $\eps^{N'K}$ in each product is a sum of $\binom{N'K+2}2$ rank-one tensors \cite{bini80}. So $T^{\otimes N'}$ has rank at most $R=\binom{N'K+2}2r^{N'}$ over $F$, hence is a restriction of $\langle R\rangle$, and $\varphi(T)^{N'}\le R$. Take $N'$-th roots and let $N'\to\infty$.
\end{proof}

\begin{proposition}[Engine]\label{prop:engine}
Let $f\in F[t_1,\dots,t_N]$ have a formal circuit with $\mus=s$, let $\sigma(x)=p_0+\Lambda x$ be an affine map $F^k\to F^N$, put $g=f\circ\sigma$, and split some coordinates of $x$ into blocks $x^{(1)},x^{(2)},x^{(3)}$. Let $T$ be the tensor $T_{abc}=\partial^3g/\partial x^{(1)}_a\partial x^{(2)}_b\partial x^{(3)}_c(0)$. Then $\varphi(T)\le6s$ for every spectral point $\varphi$ over $F$.
\end{proposition}

\begin{proof}
By the chain rule $D^3g(0)=(\Lambda^{\mathsf T})^{\otimes3}D^3f(p_0)$, so $T=(\pi_1\Lambda^{\mathsf T}\otimes\pi_2\Lambda^{\mathsf T}\otimes\pi_3\Lambda^{\mathsf T})D^3f(p_0)$ with coordinate projections $\pi_j$. Apply Lemmas~\ref{lem:line} and~\ref{lem:spectral}.
\end{proof}

\begin{corollary}\label{cor:engine}
In Proposition~\ref{prop:engine}, if $T$ equals, after relabelling bases, $\kappa\bigoplus_{i\le k}T_{a_i,b_i,c_i}$ with $\kappa\in F^\times$, then $6s\ge\sum_i(a_ib_ic_i)^{3/4}$. In particular $T=\kappa\bigoplus_{i\le k}T_m$ gives $6s\ge k\,m^{9/4}$, and $T=\kappa\langle k\rangle$ gives $6s\ge k$.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:engine} with the spectral point $\varphi^*$ of Input~\ref{inp:spectral}, using its additivity and $\varphi^*(\kappa T)=\varphi^*(T)$.
\end{proof}

The tensor of the cubic form $\tr(WXY)=\sum_{i,j,k}w_{ij}x_{jk}y_{ki}$, with the blocks ordered $(X,Y,W)$, is $\sum e_{jk}\otimes e_{ki}\otimes e_{ij}$, which is $T_m$ after renaming bases.

\section{From perfect matchings to the Ising polynomial}\label{sec:transfer}

\begin{lemma}[Triangle]\label{lem:triangle}
Replace a vertex of degree $3$ with edges $e_1,e_2,e_3$ by a triangle $v_1v_2v_3$, $v_k$ incident to $e_k$, with weights $p$ on $v_2v_3$, $q$ on $v_1v_3$ and $r$ on $v_1v_2$. Summed over the triangle edges, an odd edge set uses an odd number of the $e_k$, and the triangle contributes $p+qr$, $q+pr$, $r+pq$ when only $e_1$, $e_2$, $e_3$ is used, and $1+pqr$ when all three are used. For $(p,q,r)=(2,3,-\frac16)$ these are $\frac32,\frac83,\frac{35}6$ and $0$.
\end{lemma}

\begin{proof}
For each external state the compatible triangle subsets form a coset of the cycle space $\{\emptyset,\{v_1v_2,v_2v_3,v_1v_3\}\}$, which is nonempty exactly when an odd number of $e_k$ is used; enumerate.
\end{proof}

\begin{lemma}[Strict projection]\label{lem:strict}
Let $\mathrm{char}\,F=0$. Let $H$ be a graph without isolated vertices whose components all have an even number of vertices, and give each edge either a nonzero constant of $F$ or a bare variable (a variable may label several edges). Put $m_1=|E(H)|+2\cdot\#\{\text{variable edges}\}\le3|E(H)|$. There are a simple graph $H''$ of maximum degree $3$ with $|V(H'')|\le8m_1$ and $|E(H'')|\le11m_1$, a p-projection $\pi$ (each edge of $H''$ receives a bare variable of $H$ or a rational constant), and $\kappa\in\Q^\times$ with
\[
\PM_H(x)=\kappa\,\Even_{H''}(\pi(x)).
\]
Every variable edge of $H''$ is a copy of a variable edge of $H$. If $H$ is plane, then $H''$ is planar, by local replacements inside small disks around the vertices of $H$ and thin strips along its edges.
\end{lemma}

\begin{proof}
(a) \emph{Tripling.} Let $H_1$ be $H$ with two new edges of weights $+1$ and $-1$ parallel to each variable edge. Summing over which parallel copy a perfect matching uses gives $x+1-1=x$, so $\PM_{H_1}=\PM_H$; the constant edges of $H_1$ span every component of $H$.

(b) \emph{Chains.} Order the $d$ edges of $H_1$ at each vertex $v$ (for plane $H$, by the rotation, with parallel copies consecutive) and replace $v$ by a path $c_1w_1c_2w_2\cdots w_{d-1}c_d$ of weight-$1$ link edges, $c_k$ receiving the $k$-th edge. In a perfect matching of the result $H'$ exactly one $c_k$ is matched outside the chain: removing $c_k$ leaves two subpaths with $2(k-1)$ and $2(d-k)$ vertices, each with a unique perfect matching, while removing no $c$ or at least two leaves an odd count or an odd subpath. Hence $\PM_{H'}=\PM_H$. In $H'$ the chain ends have degree at most $2$, the $w$'s degree $2$, and each inner $c_k$ degree $3$ with one external edge.

(c) \emph{Triangles and port normalization.} Replace each inner $c_k$ by the triangle of Lemma~\ref{lem:triangle} with $(p,q,r)=(2,3,-\frac16)$, putting its external edge at the corner with factor $c_1=\frac32$, the link toward $w_{k-1}$ at the corner with factor $c_2=\frac83$, and the link toward $w_k$ at the corner with factor $c_3=\frac{35}6$; multiply the weight of each link at a corner of the second kind by $c_1/c_2$ and at a corner of the third kind by $c_1/c_3$. Each link meets at most one triangle, since its other end is a $w$. Call the result $H''$, with weights $w$. In an odd edge set of $H''$ every vertex of degree at most $2$ uses exactly one edge and every triangle exactly one external edge, so odd sets correspond to perfect matchings of $H'$, and each triangle contributes the factor $c_1$. Hence $\Odd_{H''}(w)=c_1^{T}\PM_H(x)$, where $T$ is the number of triangles. No variable edge was rescaled.

(d) \emph{$V$-join.} The constant edges of $H''$ span every component, and each component of $H''$ has an even number of vertices (a chain of a degree-$d$ vertex has $2d-1$ vertices and each triangle adds $2$, so parities agree with $H$). Lemma~\ref{lem:vjoin} with a $V$-join inside a spanning forest of the constant edges gives $\Odd_{H''}(w)=w^J\Even_{H''}(\tilde w)$, where $\tilde w$ inverts only nonzero rational constants. So $\PM_H=\kappa\Even_{H''}(\tilde w)$ with $\kappa=c_1^{-T}w^J$ and $\pi=\tilde w$.

The counts follow from $\sum_v(2d_v-1)\le4m_1$ chain vertices, at most $2m_1$ inner ones, $m_1$ external edges, at most $4m_1$ links and three edges per triangle. $H''$ is simple because every vertex has at most one external edge. Each step is a planar local replacement.
\end{proof}

\begin{remark}[Scalars]\label{rem:scalars}
A disjoint $4$-cycle with constant weights $a_1,\dots,a_4$ multiplies $\Even$ by $1+a_1a_2a_3a_4$, so $\kappa$ can be absorbed: $\PM_H=\Even_{H''\sqcup C_4}(\pi')$ exactly. For $\Cut$, a disjoint edge of weight $y$ multiplies by $2+2y$.
\end{remark}

\begin{corollary}[Cut form]\label{cor:cutform}
Under the hypotheses of Lemma~\ref{lem:strict} there are a simple graph $H'''$ with $O(|E(H)|)$ vertices, a p-projection $\pi'$ and $\kappa'\in\Q^\times$ with $\PM_H(x)=\kappa'\,\Cut_{H'''}(\pi'(x))$.
\end{corollary}

\begin{proof}
Run the proof of Lemma~\ref{lem:strict} with the parallel copies $(\rho_e,-\frac54)$ in place of $(x_e,+1,-1)$, where $\rho_e=\frac54+\frac34x_e$, and with every constant edge of $H$ multiplied by $\frac34$; then $\PM_{H_1}=(\frac34)^{|V(H)|/2}\PM_H$, and $\Even_{H''}(\tilde w)$ has constant weights and the affine weights $\rho_e$ on the variable copies. A two-terminal $\Cut$ gadget has, after summing its internal spins, a weight $a+bs$ in $s=\sigma_u\sigma_v$; a single edge of weight $y$ has $(a,b)=(\frac{1+y}2,\frac{1-y}2)$, series composition gives $2(a_1a_2,b_1b_2)$ and parallel composition $(a_1a_2+b_1b_2,\,a_1b_2+a_2b_1)$. Replace each edge of $H''$ by a gadget whose ratio $b/a$ equals its $\Even$ weight: a constant $c\ne-1$ by one edge of weight $\frac{1-c}{1+c}$; $c=-1$ by two edges of weights $-\frac13$ and $3$ in series ($a=\frac43$, $b=-\frac43$); a variable copy $\rho_e$ by the path $u\overset{1/3}{-}p\overset{x_e}{-}q\overset{0}{-}v$ in parallel with an edge $u\overset{-1/3}{-}v$, which has $a=\frac49$ and $b=\frac59+\frac{x_e}3$. Then $\Cut_{H'''}=2^{|V(H'')|}\prod_ga_g\cdot\Even_{H''}(b/a)$ by (R1), and all weights of $H'''$ are bare variables or constants.
\end{proof}

For the planar lower bound we need better constants than Lemma~\ref{lem:strict} gives, and an affine projection suffices there. For $m\times m$ matrices $X,Y,W$ of independent variables and $N=3m$ let
\begin{equation}\label{eq:blockmatrix}
M_m=M_m(X,Y,W)=\begin{pmatrix}I&X&0\\0&I&Y\\W&0&I\end{pmatrix}.
\end{equation}
The Schur complement of the upper left $2m\times2m$ block is $I+WXY$, so $\det M_m=\det(I+WXY)$. Since $\det(I+A)$ is the sum of the principal minors of $A$ and $WXY$ has entries of degree $3$, $\det M_m=1+\tr(WXY)+(\text{terms of degree}\ge6)$.

\begin{proposition}[Affine version on Curticapean--Wang graphs]\label{prop:affine}
For every $m\ge1$, with $L_m=48m+5$, there are an affine map $\sigma_m:F^{3m^2}\to F^{E(\Lambda_{L_m})}$ and $\kappa_m\in F^\times$ with
\[
Z_{L_m}(\sigma_m(X,Y,W))=\kappa_m\det(I+WXY).
\]
Each coordinate of $\sigma_m$ is a constant or $a_e+b_ez$ with $b_e\ne0$ for a single variable $z$ of $(X,Y,W)$, each variable occurs in exactly one coordinate, and all edges outside a $(48m+5)\times(36m+5)$ sub-box get $0$.
\end{proposition}

\begin{proof}
Let $G_M$ be the graph $G_X$ of Input~\ref{inp:cw} for the $N\times N$ matrix $X=M_m$; substituting the entries of $M_m$ into the identity gives $\PM_{G_M}(w)=\det M_m$, where the edge $\ell_{ij}T_{ij}$ carries $1-(M_m)_{ij}\in\{1,0,1-z\}$ and all other edges carry $\pm1$. Apply Lemma~\ref{lem:triangle} at every vertex of degree $3$ with $(p,q,r)=(2,3,-\frac16)$, and give each edge $e=uv$ of $G_M$ the weight $w_e/(\alpha_{u,e}\alpha_{v,e})$, where $\alpha_{v,e}\in\{\frac32,\frac83,\frac{35}6\}$ is the factor of the corner of $v$ at which $e$ arrives ($\alpha_{v,e}=1$ if $\deg v\le2$). The proof of Lemma~\ref{lem:strict}(c) gives $\Odd_G(t)=\PM_{G_M}(w)$ for the resulting graph $G$ and weights $t$. Let $E_c$ consist of the triangle edges and the edges of $G_M$ other than the $\ell_{ij}T_{ij}$; their weights are nonzero constants, and $(V(G),E_c)$ is connected because $G_X$ minus the edges $\ell_{ij}T_{ij}$ is connected. Since $|V(G)|=18N^2+6N$ is even, Lemma~\ref{lem:vjoin} gives a $V$-join $J\subseteq E_c$ and $\Odd_G(t)=t^J\Even_G(\tilde t)$, where $\tilde t$ inverts only constants and leaves the weights $(1-z)/(\alpha\alpha')$ on the variable edges. Finally, $G$ has an orthogonal drawing in the $(16N+5)\times(12N+5)$ box (Appendix~\ref{app:scale4}), and Lemma~\ref{lem:minors} turns it into the substitution $\sigma_m$, with $\kappa_m=(t^J)^{-1}$.
\end{proof}

For the trichotomy we need drawings of the graphs of Lemma~\ref{lem:strict} in boxes.

\begin{lemma}[Drawing in a refined grid]\label{lem:scale40}
Let $H$ satisfy the hypotheses of Lemma~\ref{lem:strict}, with vertices in the $a\times b$ grid and every edge joining grid neighbours, such that the graph $H_1$ of step~(a) of that proof has at most $4$ parallel edges between any two vertices. Let $H''$ be built from $H$ as in Lemma~\ref{lem:strict} with the counterclockwise order at each vertex, parallel copies consecutive. Then $H''\sqcup C_4$ is a topological minor of $\Lambda_L$ for $L=40\max(a,b)+3$.
\end{lemma}

The explicit drawing is in Appendix~\ref{app:scale40}.

\begin{lemma}[Two layers]\label{lem:twolayer}
Every graph $K$ with $M$ vertices and $E$ edges is a minor of the $(2E+1)\times(2M+1)\times2$ box of $\Z^3$, hence of the $L\times L\times2$ and $L\times L\times L$ boxes whenever $L\ge2\max(E,M)+1$.
\end{lemma}

\begin{proof}
Number the vertices $v_1,\dots,v_M$ and edges $e_1,\dots,e_E$. For $e_k=v_iv_j$ with $i<j$ let $S_k=\{(2k,y,1):2i\le y\le2j-1\}$. Let the branch set of $v_i$ be the layer-$0$ row $\{(x,2i,0)\}$ together with every $S_k$ whose lower end is $v_i$ and every point $(2k,2i,1)$ for which $e_k$ has upper end $v_i$. Branch sets are connected through vertical bonds at $(2k,2i)$, disjoint since segments have distinct first coordinates and rows distinct second coordinates, and $e_k$ is represented by the bond $(2k,2j-1,1)(2k,2j,1)$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:ising} and~\ref{thm:pm}}\label{sec:planar}

\subsection{Lower bounds}

\begin{proof}[Proof of Theorem~\ref{thm:ising}(a)]
Let $C$ compute $Z_{L,M}$ with $\mus(C)=s$.

\emph{Unit squares.} For $i\le\lfloor L/2\rfloor$ the unit squares with columns $\{2i-1,2i\}$ and rows $\{1,2\}$ are vertex-disjoint. Give three edges of the $i$-th square variables $a_i,b_i,c_i$, the fourth $1$, and all other edges $0$. Then $Z_{L,M}\circ\sigma=\prod_i(1+a_ib_ic_i)$, whose cubic tensor on the blocks $(a,b,c)$ is $\langle\lfloor L/2\rfloor\rangle$, and Corollary~\ref{cor:engine} gives $6s\ge\lfloor L/2\rfloor$.

\emph{Blocks.} Let $M\ge53$, $m=\lfloor(M-5)/48\rfloor\ge1$ and $k=\lfloor L/M\rfloor$. The $k$ vertex-disjoint $M\times M$ sub-boxes with columns $(i-1)M+1,\dots,iM$ each contain a copy of the configuration of Proposition~\ref{prop:affine}, with its own variables $(X_i,Y_i,W_i)$; all other edges get $0$. Since $\Even$ of a disjoint union is the product,
\[
Z_{L,M}\circ\sigma=\prod_{i\le k}\kappa_m\det(I+W_iX_iY_i)=\kappa_m^k\Bigl(1+\sum_i\tr(W_iX_iY_i)+(\text{degree}\ge6)\Bigr).
\]
The cubic tensor on the blocks $(\bigoplus X_i,\bigoplus Y_i,\bigoplus W_i)$ is $\kappa_m^k\bigoplus_iT_m$, and Corollary~\ref{cor:engine} gives $6s\ge k\,m^{9/4}$.

\emph{Constants.} For $M\ge53$, $\lfloor(M-5)/48\rfloor\ge(M-5)/96\ge M/106$ and $\lfloor L/M\rfloor\ge L/(2M)$, so $s\ge LM^{5/4}/(12\cdot106^{9/4})$. For $2\le M\le52$, $s\ge\lfloor L/2\rfloor/6\ge L/18\ge LM^{5/4}/(18\cdot52^{5/4})$, which is larger than $LM^{5/4}/(12\cdot106^{9/4})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pm}]
Substituting for each edge variable of $G_m$ its weight in $G_M$ ($\pm1$, $0$ or $1-z$) is an affine map $\sigma$ with $\PM_{G_m}\circ\sigma=\det M_m=\det(I+WXY)$ (Proposition~\ref{prop:affine}, first step). Proposition~\ref{prop:engine} with the blocks $X,Y,W$ and Corollary~\ref{cor:engine} give $6\mus\ge m^{9/4}$. Finally $n_m=6(3m)^2+6(3m)\le72m^2$.
\end{proof}

\begin{remark}[Determinant]
The same argument with $\sigma(X,Y,W)=M_m$ shows $\mus(\det_{3m})\ge m^{9/4}/6$ for the generic determinant in formal circuits with divisions.
\end{remark}

\subsection{Low-temperature form}

\begin{proof}[Proof of Theorem~\ref{thm:ising}(c), lower bound]
The dual of $\Lambda_{L+1,M+1}$ is $\Lambda_{L,M}$ (its inner faces) together with an outer vertex $o$ joined to the boundary faces by the duals of the boundary edges. Setting $x_e=0$ on all boundary edges of $\Lambda_{L+1,M+1}$ contracts the boundary cycle (Lemma~\ref{lem:minors}; the last edge becomes a loop, whose variable does not occur), which in the dual deletes all edges at $o$. By (R3),
\[
Z_{L,M}(t)=\tfrac12\,C_{L+1,M+1}(\pi'(t)),
\]
with $t$ placed on the interior edges and $0$ on the boundary edges. For $3\le M\le L$, Proposition~\ref{prop:engine} accepts the affine map $\pi'\circ\sigma$, so the proof of (a) for $Z_{L-1,M-1}$ applies to $C_{L,M}$.
\end{proof}

\subsection{Upper bounds}

\paragraph{Gadget graph.} For $M\ge2$ let $\Gamma$ be the following graph. A box vertex $v$ of degree $d\in\{2,3,4\}$ gets one terminal per incident box edge and: for $d=2$, an edge of weight $1$ between its two terminals; for $d=3$, a copy of $K_4$ on the terminals $a,b,c$ and a centre $z$, with weights $ab=1$, $bc=-1$, $ca=1$, $za=zb=zc=1$; for $d=4$, two such $K_4$ gadgets for a split $v_1$ (two consecutive edges and a new edge $f$) and $v_2$ (the other two and $f$), joined by an edge of weight $1$ between their $f$-terminals. Each box edge $e=uv$ becomes an edge of weight $t_e$ between the corresponding terminals of $u$ and $v$. $\Gamma$ is planar and $|V(\Gamma)|\le8LM$.

\begin{lemma}\label{lem:gamma}
For every set $R$ of box vertices, with $V_R$ the gadget vertices of $R$, $\PM_{\Gamma[V_R]}(t)=\Even_{\Lambda[R]}(t)$. In particular $\PM_\Gamma=Z_{L,M}$.
\end{lemma}

\begin{proof}
A perfect matching of $\Gamma[V_R]$ uses a set $F$ of terminal-to-terminal edges inside $R$, and the remaining gadget vertices are matched inside their gadgets. The $K_4$ gadget has weight $1$ when $0$ or $2$ terminals are matched externally (with none, $ab\cdot zc+bc\cdot za+ca\cdot zb=1-1+1$) and $0$ otherwise; the edge gadget and the split gadget have the same parity behaviour (in the split, $f$ is used exactly when the degree at $v_1$ is odd).
\end{proof}

\paragraph{Pfaffian orientation.} By Kasteleyn's theorem \cite{kasteleyn63,kasteleyn67} the planar graph $\Gamma$ has an orientation $D$ such that the skew matrix $A=A_D(w)$ ($A_{uv}=w_{uv}$ if $u\to v$, $-w_{uv}$ if $v\to u$) satisfies $\Pf A=\pm\PM_\Gamma(w)$ for indeterminate weights.

\begin{lemma}[Inheritance]\label{lem:inherit}
If $D$ is a Pfaffian orientation of $\Gamma$ and $\Gamma[V\setminus S]$ has a perfect matching $M_0$, then $D$ restricted to $\Gamma[S]$ is a Pfaffian orientation of $\Gamma[S]$.
\end{lemma}

\begin{proof}
Order $V$ with $S$ first. For a perfect matching $M$ of $\Gamma[S]$, the Pfaffian term of $M\cup M_0$ is the product of the term of $M$ in $A[S]$ and the term of $M_0$ in $A[V\setminus S]$. All terms $M\cup M_0$ have the same sign, so all terms $M$ do.
\end{proof}

$\Gamma[V\setminus V_R]$ has the perfect matching that uses one internal perfect matching of each gadget, so $\Pf(A[V_R])=\pm\Even_{\Lambda[R]}(t)$, which is nonzero (it has constant term $1$).

\begin{lemma}[Matrix multiplication]\label{lem:mm}
For every $\eps>0$ there are division-free bilinear algorithms over $F$ that multiply $b\times b$ matrices with entries in any $F$-algebra, not necessarily commutative, using $MM(b)\le C_{F,\eps}b^{9/4+\eps}$ operations.
\end{lemma}

\begin{proof}
By Input~\ref{inp:omega}, $s\times s$ matrices have formal circuits with $O_{F,\eps}(s^{9/4+\eps})$ gates, hence $\rk_F(T_s)\le s^{9/4+\eps}$ for large $s$. A rank-$r$ decomposition of $T_s$ is a bilinear algorithm for $s\times s$ block matrices valid over noncommutative coefficient rings, and recursion gives $O(b^{\log_sr})$ division-free operations \cite{strassen69}.
\end{proof}

\begin{lemma}[Dense Pfaffian and inverse]\label{lem:densepf}
Let $K\supseteq F$ be a field and $P\in K^{b\times b}$ skew-symmetric and nonsingular. There is a straight-line program over $K$ of length $O(MM(b))$ computing $\Pf(P)$ and $P^{-1}$ from the entries of $P$, dividing only by nonzero elements of $K$; it depends on $P$ only through a permutation chosen in advance.
\end{lemma}

\begin{proof}
Some $P_{ij}\ne0$; move $i,j$ to the first two positions, take the Schur complement (again skew and nonsingular) and recurse. This gives a permutation $Q$ such that $P'=QPQ^{\mathsf T}$ has all leading $2j\times2j$ sub-Pfaffians nonzero. For such $P'$ split at an even $h\approx b/2$ and put
\[
P'=\begin{pmatrix}A&B\\-B^{\mathsf T}&D\end{pmatrix},\qquad S=D+B^{\mathsf T}A^{-1}B,\qquad
\begin{pmatrix}I&0\\B^{\mathsf T}A^{-1}&I\end{pmatrix}P'\begin{pmatrix}I&-A^{-1}B\\0&I\end{pmatrix}=\begin{pmatrix}A&0\\0&S\end{pmatrix}.
\]
The outer factors are transposes of each other ($A^{-\mathsf T}=-A^{-1}$) with determinant $1$, so $\Pf(P')=\Pf(A)\Pf(S)$; the leading sub-Pfaffians of $A$ are those of $P'$ and those of $S$ are their ratios by $\Pf(A)$; and $P'^{-1}$ follows from $A^{-1}$ and $S^{-1}$ by the block-inverse formula with a constant number of products. The recursion $T(b)\le2T(b/2)+O(MM(b))$ gives $O(MM(b))$. Finally $\Pf(P)=\det(Q)\Pf(P')$ and $P^{-1}=Q^{\mathsf T}P'^{-1}Q$.
\end{proof}

\paragraph{Nested dissection.} The dissection tree of $\Lambda_{L,M}$ has rectangles of box vertices as nodes: a rectangle $R$ of height $h$ and width $w$ with $hw\le4$ is a leaf, and otherwise $R$ is cut by its middle column if $w\ge h$, else by its middle row, into $R_1$, the separator line $S$, and $R_2$. Let $\partial R$ be the set of box vertices outside $R$ adjacent to $R$. Gadget vertices of a box vertex are adjacent only to gadget vertices of the same or an adjacent box vertex, so $A[V_x,V_R]=0$ for $x\notin R\cup\partial R$.

\begin{proposition}\label{prop:nd}
Let $K\supseteq F$ be a field, $\tau\in K^{E(\Lambda)}$ with $\Even_{\Lambda[R]}(\tau)\ne0$ for every rectangle $R$ of the dissection tree, and $A=A_D(\tau)$. Then $\Pf(A)=\pm\Even_\Lambda(\tau)$ is computed from $\tau$ and constants of $F$ by a straight-line program over $K$ of length $O(L\,M^{\omega'-1})$, where $MM(b)=O(b^{\omega'})$ with $\omega'=9/4+\eps$, dividing only by nonzero elements of $K$.
\end{proposition}

\begin{proof}
Bottom-up, compute for each node $R$ the pair
\[
\pi_R=\Pf(A[V_R]),\qquad \Phi_R=-A[V_{\partial R},V_R]\,A[V_R]^{-1}A[V_R,V_{\partial R}],
\]
where $\Phi_R$ is the update that eliminating $V_R$ makes on $V_{\partial R}\times V_{\partial R}$; $A[V_R]$ is invertible because $\pi_R=\pm\Even_{\Lambda[R]}(\tau)\ne0$. At a leaf apply Lemma~\ref{lem:densepf} to $A[V_R]$. At an internal node $R=R_1\cup S\cup R_2$, $A[V_{R_1\cup R_2}]$ is block diagonal, and eliminating $V_{R_1}$ and $V_{R_2}$ from $A[V_{R\cup\partial R}]$ leaves $\begin{pmatrix}P&Q\\-Q^{\mathsf T}&D'\end{pmatrix}$ on $V_S\cup V_{\partial R}$, where $P$, $Q$, $D'$ are the corresponding blocks of $A$ plus the restrictions of $\Phi_{R_1}+\Phi_{R_2}$ (note $\partial R_j\subseteq S\cup\partial R$). Then $\pi_R=\pm\pi_{R_1}\pi_{R_2}\Pf(P)$, so $\Pf(P)\ne0$, Lemma~\ref{lem:densepf} applies to $P$, and $\Phi_R=(D'-A[V_{\partial R}])+Q^{\mathsf T}P^{-1}Q$. The cost of the node is $O(MM(8(|S|+|\partial R|)))$, and at the root $\Pf(A)=\pm\pi_{\mathrm{root}}$.

While a node spans the full height $M$ ($w\ge h=M$), $|S|=M$ and $|\partial R|\le2M$; there are $O(L/M)$ such nodes, each costing $O(M^{\omega'})$. Below them every rectangle has aspect ratio at most $2$ up to rounding, $|S|+|\partial R|\le3a+4$ for maximal side $a$, and $a$ halves every two levels, so a subtree rooted at a rectangle of maximal side $a$ costs $\sum_d2^dO((a2^{-d/2})^{\omega'})=O(a^{\omega'})$ because $\omega'>2$. There are $O(L/M)$ such subtrees with $a\le M$, for a total of $O((L/M)M^{\omega'})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ising}(b) and the upper bound in (c)]
For (b) (with $M\ge2$; $Z_{L,1}=1$) apply Proposition~\ref{prop:nd} with $K=F(t)$ and $\tau=t$; each $\Even_{\Lambda[R]}(t)$ has constant term $1$. The entries of $A$ are $\pm t_e$ or constants, so this is a formal circuit, of size $O(LM^{\omega'-1})=O_{F,\eps}(LM^{5/4+\eps})$. For (c), $\Lambda_{L,M}^*$ is a minor of $\Lambda_{L+1,M+1}$ (the inner vertices form the face grid, and contracting a spanning path of the outer ring and deleting its last edge produces the outer vertex), so by (R3) and Lemma~\ref{lem:minors} $C_{L,M}(x)=2Z_{L+1,M+1}(\pi(x))$ with $\pi$ equal to $x$ on the corresponding edges, $1$ on the ring path and $0$ on the last ring edge. Apply Proposition~\ref{prop:nd} with $K=F(x)$ and $\tau=\pi(x)$: each $\Even_{\Lambda[R]}(\pi(x))$ has as constant term the number of even subsets of the edges of $R$ set to $1$, a positive integer.
\end{proof}

\section{The dimension trichotomy}\label{sec:trich}

\subsection{Bounded pathwidth}

\begin{proof}[Proof of Theorem~\ref{thm:trich}(i)]
Take a nice path decomposition with introduce-vertex, introduce-edge and forget-vertex steps, $N=2n+m$ in all. For $\Even$ the state is the parity vector $p\in\{0,1\}^B$ of the degrees in the current bag $B$: introducing $v$ appends $p_v=0$; introducing $uv$ maps $p$ to $p$ (entry $1$) or to $p\oplus e_u\oplus e_v$ (entry $t_{uv}$); forgetting $v$ keeps the states with $p_v=0$. So $\Even_G=T_1T_2\cdots T_N$ is a $1\times1$ product of matrices of order at most $D=2^{k+1}$ with entries in $\{0,1,t_e\}$ and at most two nonzero entries per row, which is an ABP of size at most $4ND$. For formulas, an entry of a product of $N$ matrices is $\sum_j(\text{entry of the first }\lceil N/2\rceil)(\text{entry of the rest})$, so $F(N)+2\le 2D(F(\lceil N/2\rceil)+2)$ with $F(1)=0$, whence $F(N)\le4D\,N^{\log_2(2D)}=2^{k+3}N^{k+2}$. For $\Cut$ the state is the spin vector on the bag: introducing a vertex branches over both spins, introducing $uv$ multiplies by $x_{uv}$ on unequal spins, and forgetting sums. The $L\times w$ strip has pathwidth at most $w$ (bags of size $w+1$), so its polynomials have formulas of size at most $2^{w+3}(4Lw)^{w+2}$.
\end{proof}

\subsection{\texorpdfstring{Boxes of $\Z^2$}{Boxes of Z2}}

\begin{proof}[Proof of Theorem~\ref{thm:trich}(ii)]
\emph{Hardness.} Input~\ref{inp:cw} with $X=-Y$ gives $\det_m(Y)=(-1)^m\PM(G_{-Y})$, where $G_{-Y}$ is a subgraph of the $3m\times5m$ grid with weights $\pm1$ and $1+y_{ij}$ (edges of weight $0$ deleted). Split each edge of weight $1+y_{ij}$ into parallel edges of weights $1$ and $y_{ij}$; this gives a grid multigraph $H$ of multiplicity at most $2$ with bare variables and constants $\pm1$, whose components have even order because $\PM_H=\pm\det_m\ne0$. Lemma~\ref{lem:strict} (tripling raises the multiplicity to at most $4$), Lemma~\ref{lem:scale40} with $(a,b)=(3m,5m)$, Remark~\ref{rem:scalars} (absorbing $(-1)^m\kappa$ into $C_4$) and Lemma~\ref{lem:minors} give $\det_m(Y)=\Even_{\Lambda_L}(\pi_m(Y))$ with $L=200m+3$. Every family in $\VBP$ is a p-projection of determinants of polynomial order (Input~\ref{inp:vbp}); composing gives $\VBP$-hardness. For $\Cut$: setting $x_e=0$ on the boundary edges of $\Lambda_{L+1}$ gives $\Cut_{\Lambda_{L+1}}=2\Even_{\Lambda_L}$ with the variables on the interior edges (as in the proof of Theorem~\ref{thm:ising}(c)), and the factor $2$ is absorbed into the $4$-cycle of Remark~\ref{rem:scalars}.

\emph{Membership.} Split each degree-$4$ vertex of $\Lambda_L$ into two adjacent degree-$3$ vertices, each taking two consecutive edges; by Lemma~\ref{lem:minors} $\Even_{\Lambda_L}=\Even_{\Lambda'}(t,t_{\mathrm{new}}=1)$ with $\Lambda'$ planar of maximum degree $3$. For a plane graph $G$ of maximum degree at most $3$ let $G^F$ replace each vertex $v$ by ports $p_{v,e}$, one per incident edge, plus: for degree $3$, a vertex joined to the three ports and the edge $p_1p_2$; for degree $2$, the edge $p_1p_2$; for degree $1$, a vertex joined to $p_1$ (all of weight $1$); and join $p_{u,e}p_{v,e}$ with weight $t_e$. Then $\Even_G=\PM(G^F)$: for a perfect matching with external edge set $F$, the number of completions at $v$ is $1$ if $|F\cap\delta(v)|$ is even and $0$ otherwise. $G^F$ is planar, so Input~\ref{inp:fkl} gives a skew circuit of polynomial size, hence an ABP (Input~\ref{inp:vbp}). For $\Cut_{\Lambda_L}=2\Even_{\Lambda_L^*}$ the same argument applies after subdividing parallel edges of the planar dual and splitting the outer vertex into a path of degree-$3$ vertices joined by edges of weight $1$.

\emph{Formula lower bound.} If $\Even_{\Lambda_L}$ has a formula of size $s$, then with $m=\lfloor(L-3)/200\rfloor$ the box $\Lambda_L$ contains $\Lambda_{200m+3}$, so by the hardness part and Lemma~\ref{lem:minors} $\det_m$ has a formula of size at most $s$ (a p-projection only changes leaves). Input~\ref{inp:formula} gives $s\ge m^{c_0\log\log m}$; since $m\ge L/400$ for $L\ge1000$ and $n=L^2$, $s\ge n^{c\log\log n}$ for some $c>0$ and all $L\ge L_0$. If instead $\Even_{\Lambda_L}$ lies in the Zariski closure of outputs of size-$s$ formulas, so does $\det_m=\Even_{\Lambda_L}\circ\pi_m$ (substitution is linear on coefficient vectors and preserves formula size), and $\det_m$ is its own degree-$m$ component. The cut form follows through $\Cut_{\Lambda_{L+1}}=2\Even_{\Lambda_L}$.
\end{proof}

\subsection{Non-planar lattices}

\begin{proof}[Proof of Theorem~\ref{thm:trich}(iii)]
\emph{Completeness.} Apply Lemma~\ref{lem:strict} to $H=K_{m,m}$ with all edges variable, so that $\PM_H=\Per_m$: by Remark~\ref{rem:scalars}, $\Per_m=\Even_{H''\sqcup C_4}(\pi')$ with $H''\sqcup C_4$ simple, with at most $24m^2+4$ vertices and $33m^2+4$ edges. It is a subgraph of $K_{24m^2+4}$, hence a minor of $B_\ell$ for $\ell\ge C(24m^2+4)^b$, and of the two-layer box of side $66m^2+9$ by Lemma~\ref{lem:twolayer}; Lemma~\ref{lem:minors} gives the p-projection. $\Per$ is $\VNP$-complete in characteristic $0$ (Input~\ref{inp:per}). Membership in $\VNP$ follows from Valiant's criterion \cite{valiant79}, since
\begin{gather*}
\Even_{B}(t)=\sum_{\beta\in\{0,1\}^{E}}\prod_{v}\tfrac12\Bigl(1+\prod_{e\ni v}(1-2\beta_e)\Bigr)\prod_e(1-\beta_e+\beta_et_e),\\
\Cut_B(x)=\sum_{s\in\{0,1\}^V}\prod_{uv\in E}\bigl(1+(x_{uv}-1)(s_u-s_v)^2\bigr),
\end{gather*}
with summands of polynomial circuit size. For the hardness of $\Cut$ use Corollary~\ref{cor:cutform} in place of Lemma~\ref{lem:strict} (with $H=K_{m,m}$, and a disjoint edge to absorb the scalar).

\emph{Circuit lower bound.} Let $N$ be large and $H_N$ as in Input~\ref{inp:perm}: bipartite, maximum degree $3$, $N+N$ vertices, at most $3N$ edges, each edge its own variable. Since $\PM_{H_N}\ne0$, its components have even order and it has no isolated vertex. Lemma~\ref{lem:strict} gives $\PM_{H_N}=\kappa\Even_{H''}(\pi(x))$ with $H''$ simple, $|V(H'')|\le72N$ and $|E(H'')|\le99N$. Given $\ell$, let $N=\lfloor(\ell/C)^{1/b}/72\rfloor$; then $H''\subseteq K_{72N}$ is a minor of $B_\ell$, and $\PM_{H_N}=\kappa P_{B_\ell}(\pi_\ell(x))$ for a p-projection $\pi_\ell$. A circuit of size $s$ for $P_{B_\ell}$ yields, after substituting variables and constants (free) and one scalar gate, a circuit of size $s+1$ with output $\PM_{H_N}$, which is homogeneous of degree $N$; so $s+1\ge\exp(c_1(\log N)^2/(\log\log N)^2)$. Since $n\le C\ell^a$, $\log N\ge(\log n)/(ab)-O(1)$ and $\log\log N\le\log\log n$, which gives the bound with $c$ depending only on $a,b$ (for the two-layer box one can take $N=\lfloor(L-1)/198\rfloor$ directly). For the border version, if $P_{B_\ell}$ is a Zariski limit of outputs $f$ of size-$s$ circuits, then $\kappa f\circ\pi_\ell$ approaches $\PM_{H_N}$, and taking degree-$N$ components (a linear map) puts $\PM_{H_N}$ in the closure of degree-$N$ components of outputs of size-$(s+1)$ circuits. For $\Cut$ use Corollary~\ref{cor:cutform}, whose graph $H'''$ has $O(N)$ vertices, and the $\Cut$ case of Lemma~\ref{lem:minors}.

\emph{Determinants and Pfaffians.} If $P_{B_\ell}=\det A$ with $A$ of order $M'$ with affine entries, then $P_{B_\ell}$ has a division-free circuit of size polynomial in $M'$ and $|E(B_\ell)|\le n^{O(1)}$ \cite{berkowitz84} (see \cite[\S1.2, p.~3]{oai379d}), so the circuit bound forces $M'\ge\exp(c'(\log n)^2/(\log\log n)^2)$. If $P_{B_\ell}=\Pf A$, then $\det A=P_{B_\ell}^2$; put $g=\det A/P_{B_\ell}(0)^2-1$, which vanishes at $0$ ($P_{B_\ell}(0)$ is $1$ for $\Even$ and $2^{\#\text{components}}$ for $\Cut$). In $F[[t]]$ the square root of $1+g$ with constant term $1$ is unique, so $P_{B_\ell}=P_{B_\ell}(0)\bigl[\sum_{k=0}^D\binom{1/2}{k}g^k\bigr]_{\le D}$ with $D=|E(B_\ell)|$, where $[\cdot]_{\le D}$ keeps the components of degree at most $D$; this is a circuit of size polynomial in $M'$ and $n$, and the same conclusion follows.
\end{proof}

\subsection{Remarks}

\begin{remark}[Characteristic $2$]\label{rem:char2}
Let $\mathrm{char}\,F=2$. (a) $\Cut_G\equiv0$, because each cut arises from $2^{c(G)}$ sets $S$; the meaningful cut form is $\sum_{\text{cuts }C}x^C$, which equals $\Even_{G^*}$ for connected plane $G$. Theorem~\ref{thm:trich}(i) holds for $\Even$, since the transfer matrices use no division. (b) $\Even_G$ has polynomial-size ABPs for every graph $G$: replacing each vertex of degree $d$ by a clique on its $d$ ports (plus one vertex if $d$ is odd) and joining ports by the edge variables gives a graph $G^K$ whose perfect matchings with external set $F$ have $\prod_v(d'_v-|F\cap\delta(v)|-1)!!$ completions, which is odd exactly when every $|F\cap\delta(v)|$ is even, so $\PM(G^K)\equiv\Even_G\pmod2$; in characteristic $2$, $\PM$ is the Pfaffian of the Tutte matrix, and Pfaffians are path polynomials of polynomial-size acyclic digraphs \cite[Thm.~12]{msv04} (as used in the proof of \cite[Thm.~9]{fkl}). So the non-planar hardness of Theorem~\ref{thm:trich}(iii) fails in characteristic $2$. (c) Over a field of characteristic $2$ containing $\F_4=\{0,1,\omega,\omega^2\}$, the triangle constants $(p,q,r)=(\omega,\omega,\omega)$ give $pqr=1=-1$ and all three port factors $\omega+\omega^2=1$, and Input~\ref{inp:cw} holds over every field, so Theorem~\ref{thm:trich}(ii) holds; the formula lower bound holds over every field of characteristic $2$, including $\F_2$, because a formula over $F$ is a formula over $F(\omega)$. Over such fields the trichotomy collapses to a dichotomy: strips are in $\VF$, and boxes of every dimension $d\ge2$ are $\VBP$-complete and outside $\VF$. (d) Over $\F_2$ itself we do not know whether $(\Even_{\Lambda_L})$ is $\VBP$-hard under p-projections with constants in $\F_2$: with weights in $\F_2$ the signature of an odd-subgraph gadget counts edge sets with a prescribed odd set, which is $0$ or a power of $2$, so no gadget of the type of Lemma~\ref{lem:triangle} exists.
\end{remark}

\begin{remark}[Cut enumerators]
De Rugy-Altherre proved that the non-symmetric cut enumerator $\sum_{V\subset[n]}\prod_{v\in V,v'\notin V}x_{v,v'}$, with independent variables $x_{v,v'}\ne x_{v',v}$, is $\VNP$-complete under c-reductions over $\Q$ \cite[Lemma~7, p.~7]{dra}. The Ising cut polynomial of $K_n$ is a projection of that polynomial, not conversely; Theorem~\ref{thm:trich}(iii) shows that the symmetric $\Cut_{K_n}$ is itself $\VNP$-hard under p-projections in characteristic $0$.
\end{remark}

\section{Generic pairwise spin models}\label{sec:pairwise}

The polynomial \eqref{eq:spinmodel} is the coloured isomorphism polynomial of Komarath, Pandey and Rahul \cite[Def.~7, p.~9]{kpr} and, for bipartite $G$, the colourful homomorphism polynomial of Dwivedi, Pago and Seppelt \cite[Def.~8.1]{dps}. It is homogeneous of degree $|E|$. OpenAI's state sum \cite[Eq.~(1.1), p.~2]{oai379c} puts the labels on edges and generic tables at vertices:
\[
Z^{\circ}_{G,q}(X)=\sum_{\alpha\in[q]^E}\prod_{v\in V}X_{v,\alpha|_{E(v)}}.
\]
We use the following statements, for every field: \cite[Thm.~6.1, p.~12]{oai379c}: for every tree $G$ on $d$ vertices with $2\le d\le(\log q)^{1/3}$ and all large $q$, the degree-component border formula size of $Z^\circ_{G,q}$ is at least $q^{c\log d}$; \cite[Thm.~5.1, p.~10]{oai379c}: for the complete binary tree $T_h$ with $h$ levels, $2^h-1\le(\log q)^{1/3}$, and $q,h$ large, the degree-component border ABP size of $Z^\circ_{T_h,q}$ is at least $q^{\Omega(\sqrt h)}$; \cite[Thm.~4.1, p.~8]{oai379c}: for the $r\times r$ grid $\Lambda_r$, $r\ge2$, $r^2\le(\log q)^{1/3}$, and large $q$, the degree-component border circuit size of $Z^\circ_{\Lambda_r,q}$ is at least $q^{\Omega(\sqrt r)}$; \cite[Lemma~2.1, p.~5]{oai379c}: an affine substitution into a homogeneous $f$ of degree $D$ with homogeneous image changes degree-component border size $s$ to $O((s+1)(D+1)^2)$ for circuits and $O((s+1)^2)$ for formulas and ABPs; \cite[Lemma~7.2, p.~18]{oai379c}: if $H$ is a loopless minor of $G$ and $q^{\max\{1,\lfloor\Delta(H)/2\rfloor\}}\le n$, then $Z^\circ_{H,q}$ is a projection of $Z^\circ_{G,n}$ by variables, $0$ and $1$.

\paragraph{Upper bounds.} These are standard dynamic programs (cf.\ \cite[Lemma~8.2]{dps} and \cite{kpr}). For formulas with $\td\le k$, take a rooted forest of depth at most $k$ on $V$ in which every edge joins a vertex to an ancestor; for $v$ and $\tau\in[q]^{\mathrm{anc}(v)}$ put $P_v(\tau)=\sum_{a\in[q]}\prod_{w\in\mathrm{anc}(v),vw\in E}X_{vw}(a,\tau_w)\prod_{c\text{ child of }v}P_c(\tau,a)$; then $Z_{G,q}=\prod_{\text{roots }r}P_r(\emptyset)$, a formula of size at most $q^k|V|^2+|V|$. For ABPs with $\pw\le k$ and circuits with $\tw\le k$, the states are assignments to the bags, giving size $O((|V|+|E|)q^{k+2})$.

\begin{lemma}[Minors and alphabets]\label{lem:spinminor}
Let $K$ be a minor of $G$ without isolated vertices. Then $Z_{G,q}(\pi(Y))=q^{i(G)}Z_{K,q}(Y)$ for a substitution $\pi$ by variables, $0$ and $1$, where $i(G)$ is the number of isolated vertices of $G$; and $Z_{K,q'}$ is a projection of $Z_{K,q}$ for $q'\le q$.
\end{lemma}

\begin{proof}
Tree edges of the branch sets get the identity matrix, the chosen edge between two branch sets gets the matrix of the corresponding edge of $K$ (transposed if needed), and every other edge gets the all-ones matrix, except that each non-isolated vertex outside all branch sets is pinned to state $1$ through one designated incident edge. For the alphabet, set every entry with an index above $q'$ to $0$.
\end{proof}

\begin{lemma}[Splitting]\label{lem:split}
Let $\Delta(H)\le3$ and fix at every vertex $u$ an order $(e_1,e_2,e_3)$ or $(e_1,e_2)$ of its edges. Let $G'$ have vertex set $E(H)$, an edge $e_1e_2$ for each vertex of degree $2$ or $3$, and an edge $e_2e_3$ for each vertex of degree $3$. Then for every $q'\ge2$, $Z^\circ_{G',q'}$ is a projection of $Z_{H,q'^2}$ by variables, $0$ and $1$. If $\Delta(H)\le2$, the same holds with $q'^2$ replaced by $q'$.
\end{lemma}

\begin{proof}
Write $\sigma_u=(\alpha_u,\beta_u)\in[q']^2$. An edge $e$ sees from $u$ the label $\alpha_u$ if $e=e_1$ at a degree-$3$ vertex, $(\alpha_u,\beta_u)$ if $e=e_2$, $\beta_u$ if $e=e_3$, $\alpha_u$ if $u$ has degree $2$, and nothing if $u$ has degree $1$. Put $X_e[\sigma_u,\sigma_v]$ equal to the variable of $e$ in $Z^\circ_{G',q'}$ indexed by the labels it sees, times the pins $[\beta_u=1]$ for $u$ of degree $2$ (on its first edge only) and $[\sigma_u=(1,1)]$ for $u$ of degree $1$. Each free label is seen by exactly the two edges joined by its edge of $G'$, which is \cite[Eq.~(1.1)]{oai379c} for $G'$.
\end{proof}

\begin{lemma}[Witnesses]\label{lem:witness}
(a) $Z^\circ_{P_d,q}$ is a projection of $Z_{P_{d+1},q}$, $P_d$ the path on $d$ vertices. (b) Ordering the edges at each internal non-root vertex of $T_h$ as (left child, parent, right child), $G'$ consists of two copies of $T_{h-1}$ with their roots joined, so $Z^\circ_{T_{h-1},q'}$ is a projection of $Z_{T_h,q'^2}$. (c) Let $W_r$ be the brick wall with vertices $(i,j)^L,(i,j)^R$, $i,j\in[r]$, edges $(i,j)^L(i,j)^R$, $(i,j)^R(i,j+1)^L$, and $(i,j)^R(i+1,j)^R$ if $i+j$ is even, $(i,j)^L(i+1,j)^L$ if odd, and let $\hat W_r$ be $W_r$ with every edge subdivided once, a subgraph of the $2r\times4r$ grid. Then $\Lambda_r$ is a minor of $G'$ for $\hat W_r$ with any orders, and $Z^\circ_{\Lambda_r,q''}$ is a projection of $Z_{\hat W_r,q''^4}$.
\end{lemma}

\begin{proof}
(a) and (b) are direct from Lemma~\ref{lem:split}. In (c), $\Delta(W_r)\le3$ and contracting the edges $(i,j)^L(i,j)^R$ gives $\Lambda_r$. In $G'$ for $\hat W_r$, the at most three half-edges at a vertex $u$ of $W_r$ induce a path, and the two halves of a subdivided edge are adjacent through the subdivision vertex, so these paths are branch sets of a $W_r$-minor of $G'$, hence $\Lambda_r\preccurlyeq G'$. With \cite[Lemma~7.2]{oai379c} ($\Delta(\Lambda_r)\le4$), $Z^\circ_{\Lambda_r,q''}$ is a projection of $Z^\circ_{G',q''^2}$, hence of $Z_{\hat W_r,q''^4}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pairwise}]
Sufficiency is the upper bounds above. For necessity, suppose $p$ of degree $k_0$ bounds the size and the parameter is unbounded on $\mathcal G$. Fix a witness size (chosen below) and $G\in\mathcal G$ containing the witness as a minor, and let $q\to\infty$ through integers prime to the characteristic, so that $q^{i(G)}\ne0$. Each projection above is a substitution by variables, $0$ and $1$ followed by a nonzero scalar, so an exact computation of $Z_{G,q}$ of size $s$ gives one of size $s+1$ of the homogeneous witness polynomial; under a degree-component border hypothesis \cite[Lemma~2.1]{oai379c} bounds the witness's degree-component border size by $O((s+1)(|E(G)|+1)^2)$ or $O((s+1)^2)$. In all cases the witness has size at most $C_Gq^{2k_0+2}$.

\emph{Formulas.} If $\td$ is unbounded, then some $G\in\mathcal G$ contains a path on $d+1$ vertices for any $d$ (a graph without a path on $\ell+1$ vertices has $\td\le\ell$, by a depth-first-search forest). By Lemmas~\ref{lem:spinminor} and~\ref{lem:witness}(a) and \cite[Thm.~6.1]{oai379c}, the size is at least $q^{c\log d}$; choose $d$ with $c\log d>2k_0+2$.

\emph{ABPs.} If $\pw$ is unbounded, then $T_h\preccurlyeq G$ for some $G\in\mathcal G$, for any $h$, by the excluded-forest theorem \cite{brst91} (as invoked in \cite[p.~19]{oai379c}). With $q=q'^2$, Lemmas~\ref{lem:spinminor} and~\ref{lem:witness}(b) and \cite[Thm.~5.1]{oai379c} give size at least $q'^{c\sqrt{h-1}}=q^{c\sqrt{h-1}/2}$; choose $h$ large.

\emph{Circuits.} If $\tw$ is unbounded, then $\Lambda_{4r}\preccurlyeq G$ for some $G\in\mathcal G$, for any $r$, by the excluded-grid theorem \cite{rs86,cc16}, and $\hat W_r\subseteq\Lambda_{2r\times4r}$. With $q=q''^4$, Lemmas~\ref{lem:spinminor} and~\ref{lem:witness}(c) and \cite[Thm.~4.1]{oai379c} give size at least $q''^{c\sqrt r}=q^{c\sqrt r/4}$; choose $r$ large.

In each case the lower bound exceeds $C_Gq^{2k_0+2}$ for large $q$. For the sequence version, with $q=n$, an unbounded parameter places each fixed witness in $G_n$ along a subsequence; reduce the alphabet to $\lfloor\sqrt n\rfloor$ or $\lfloor n^{1/4}\rfloor$ (Lemma~\ref{lem:spinminor}) and argue as above with \cite[Lemma~2.1]{oai379c} and host degree $|E(G_n)|\le n^{O(1)}$, as in the necessity proof of \cite[Thm.~7.1, p.~19]{oai379c}.
\end{proof}

\begin{remark}[What is new]\label{rem:pairwise}
OpenAI's Theorem~7.1 \cite[p.~16]{oai379c} classifies $Z^\circ_{G,q}$ (formulas: bounded component order and maximum degree; ABPs: bounded cutwidth; circuits: bounded treewidth and maximum degree). The degree conditions disappear for $Z_{G,q}$ because an edge matrix has $q^2$ entries whatever the degrees, and the windows $d\le(\log q)^{1/3}$ are harmless because the graph is fixed while $q\to\infty$. For p-families of bipartite simple graphs, Dwivedi, Pago and Seppelt \cite[Thm.~8.8, p.~41]{dps} prove $\VNP$-completeness under p-projections over every field when $\tw(F_n)\ge n^\eps$, and $\VP$- or $\VBP$-completeness under constant-depth c-reductions in characteristic $0$ when the treewidth is bounded and $\pw\ge\eps\log n$, or the pathwidth is bounded and $\td\ge\eps\log n$; with Input~\ref{inp:formula} this already gives unconditional lower bounds in those regimes. Komarath, Pandey and Rahul \cite[Thms.~4--6, pp.~11--14]{kpr} prove that the monotone circuit, ABP and formula complexities of homomorphism polynomials are $\Theta(n^{\tw+1})$, $\Theta(n^{\pw+1})$ and $\Theta(n^{\td})$. Theorem~\ref{thm:pairwise} adds the class-level characterization uniformly in $q$, for arbitrary unbounded growth, over every field, with necessity in degree-component border size and explicit bounds $q^{\Omega(\log d)}$, $q^{\Omega(\sqrt h)}$, $q^{\Omega(\sqrt r)}$ through exact projections. At fixed $q$ nothing follows from it.
\end{remark}

\section{Open problems}\label{sec:open}

\begin{enumerate}
\item \emph{General planar perfect matchings.} Does the perfect-matching polynomial of every planar $n$-vertex graph, with independent edge variables, have formal circuits of size $n^{9/8+o(1)}$? Theorem~\ref{thm:pm} is a lower bound only; Proposition~\ref{prop:nd} uses that the sub-Pfaffians of rectangles of the box are nonzero.
\item \emph{Characteristic $2$.} Is $(\Even_{\Lambda_L})_L$ $\VBP$-hard under p-projections with constants in $\F_2$ (Remark~\ref{rem:char2}(d))?
\item \emph{Site fields.} Is the Ising polynomial with an independent variable on every bond and every site $\VNP$-hard under p-projections on boxes of $\Z^2$, over every field of characteristic $0$? Jerrum's completeness theorem for monomer--dimer polynomials of grids over $\R$ \cite[Thm.~3.3]{jerrum81} is the closest known statement.
\item \emph{Potts models.} For fixed $q\ge3$, is the $q$-state Potts polynomial with one variable per bond $\VNP$-hard under p-projections on boxes of $\Z^2$?
\end{enumerate}

\paragraph{Acknowledgment and AI assistance.}
The question was prompted by OpenAI's November 2026 manuscripts on Euclidean tensor geometry \cite{oai379c,oai379d,oai379g}. Under the author's direction, AI assistants (Anthropic's Claude) developed the arguments, drafted this paper, and searched for precedents.

\appendix

\section{Explicit drawings}\label{app:drawings}

\subsection{The Curticapean--Wang graph and a drawing of it}\label{app:cw}

The gadget of \cite[Fig.~2, p.~6]{cw} is the hexagon $T\,P\,R\,B\,Q\,\ell$ with the chord $PQ$ of weight $-1$, the edge $\ell T$ of weight $1-x$, the other five hexagon edges of weight $1$, and dangling edges $t,r,b,\ell$ at $T,R,B,\ell$; its weights on the $16$ states of the dangling edges are given in \cite[Lemma~5, p.~7]{cw}. (We read the edge weights from the rendered figure.) For an $N\times N$ matrix $X$, copies $H_{i,j}$ ($0\le i,j\le N-1$) with $x=x_{ij}$ are joined by identifying the $r$-edge of $H_{i,j}$ with the $\ell$-edge of $H_{i,j+1}$ and the $b$-edge of $H_{i,j}$ with the $t$-edge of $H_{i+1,j}$; a single-edge gadget $u\,v$, dangling at $v$, is attached to each $\ell$-edge of $H_{i,0}$ and each $t$-edge of $H_{0,j}$; a single-vertex gadget is attached to each $r$-edge of $H_{i,N-1}$ and each $b$-edge of $H_{N-1,j}$; joined dangling edges have weight $1$ \cite[\S3.2, pp.~7--8]{cw}. The graph has $6N^2+6N$ vertices; gadget vertices have degree $3$, the others degree at most $2$; and removing the $N^2$ edges $\ell_{ij}T_{ij}$ leaves it connected.

The gadget is the $3\times2$ grid graph with $T=(0,1)$, $P=(1,1)$, $R=(2,1)$, $\ell=(0,0)$, $Q=(1,0)$, $B=(2,0)$. Place $H_{i,j}$ at offset $(4j,-3i)$; draw the $r$-join as the grid path $R_{i,j}\to(4j+3,-3i+1)\to(4j+3,-3i)\to\ell_{i,j+1}$ and the $b$-join as $B_{i,j}\to(4j+2,-3i-1)\to(4j+1,-3i-1)\to(4j,-3i-1)\to T_{i+1,j}$; put the single-edge gadgets at $(-2,-3i),(-1,-3i)$ (rows) and $(4j,3),(4j,2)$ (columns), and the single-vertex gadgets at $(4N-1,-3i+1)$ and $(4j+2,-3N+2)$. This is an orthogonal grid drawing (vertices at distinct grid points, edges as internally disjoint grid paths avoiding other vertices) in a $(4N+2)\times(3N+2)$ box.

\subsection{Triangles at scale four}\label{app:scale4}

Scale the drawing of Appendix~\ref{app:cw} by $4$. A degree-$3$ vertex at $c$ uses three of the four directions. Put its triangle corners at $c+d$ for the used directions $d$; route each triangle side between corners of perpendicular directions $d_1,d_2$ through $c+d_1+d_2$, and the side between the two opposite corners around the unused direction $m$, through $c+d_1+m$, $c+m$, $c+d_2+m$; the edges of $G_M$ now start at the corners. Everything a vertex adds lies in the $3\times3$ block around $c$, and after scaling the only paths meeting that block are the vertex's own edges, so the result is again a valid drawing, in a $(16N+5)\times(12N+5)$ box. For $N=3m$ this is $(48m+5)\times(36m+5)$, as used in Proposition~\ref{prop:affine}.

\subsection{Chains and triangles at scale forty}\label{app:scale40}

This proves Lemma~\ref{lem:scale40}. Put the original vertex $(i,j)$ at $P=(40i+13,40j+13)$ and let $Q_P$ be the boundary of the square $P+[-12,12]^2$. The $k$-th copy ($k\le4$) of the edge from $P$ to its eastern neighbour $P'$ leaves $Q_P$ at $P+(12,o_k)$, $o_k\in\{-6,-2,2,6\}$, and runs straight east to $P'+(-12,o_k)$; northern edges are drawn in the same way. Corridors are disjoint straight segments, and distinct squares are $16$ apart. The chain of $P$ is drawn along $Q_P$: its vertices $c_1,\dots,c_d$ are the ports in counterclockwise order starting after the corner $P+(-12,-12)$; the boundary arc between consecutive ports has even length at least $4$, and $w_k$ is its midpoint, so the two link edges are its two halves. For an inner $c_k$ at a port $z$ with outward normal $\nu$ and counterclockwise tangent $\tau$, put the triangle corners at $z+\tau$, $z-\tau$ (links) and $z+\nu$ (external edge), with sides $(z+\tau)\to(z+\tau+\nu)\to(z+\nu)$, $(z-\tau)\to(z-\tau+\nu)\to(z+\nu)$ and $(z+\tau)\to z\to(z-\tau)$, and start the three edges at the corners. The new points lie at distance $1$ from $Q_P$, between corridors (which are $4$ apart), and away from the $w$'s (at distance $2$ from ports). The drawing lies in $[0,40\max(a,b)-14]^2$; put $C_4$ on a unit square at the far corner of $\Lambda_L$.

\section{Computer checks}\label{app:checks}

The identities used were checked by small exact computations, symbolic or at random points modulo large primes. Planar bounds: the Curticapean--Wang gadget reproduces \cite[Lemma~5]{cw} on all $16$ states; the triangle, $K_4$ and degree-$4$ split gadgets have the stated signatures; $\PM(G_X)=\det X$ for $m\le3$; $\PM=\Odd=t^J\Even(\tilde t)$ with $J$ avoiding variable edges, on $G_X$ ($m\le3$), on $G_M$ ($m=1$) and on random grid subgraphs; $\det M_m=\det(I+WXY)$ with cubic part $\tr(WXY)$ for $m\le2$; the drawing of Appendix~\ref{app:scale4} is valid with the stated box for $N=1,2,3,6$; and $\Even$ of the drawn subgraph of the $53\times41$ box equals $(1+wxy)/t^J$. Upper bound: a Kasteleyn orientation of $\Gamma$ gives $\Pf(A[V_R])=\pm\Even_{\Lambda[R]}\ne0$ for all $145$ sub-rectangles of $\Lambda_2,\Lambda_3,\Lambda_4$. Trichotomy: (R1)--(R3) on small graphs; the gadget $G^F$; Lemma~\ref{lem:strict} end to end on $K_4$, $K_{3,3}$ and a $2\times3$ grid with constants and a repeated variable, with a mutation test (deleting the $-1$ copy breaks the identity); Corollary~\ref{cor:cutform} on two examples; the characteristic-$2$ clique gadget on $K_4$ and $K_5$; triangle constants exist over $\F_7$ and $\F_{11}$ but not over $\F_2,\F_3,\F_5$; the strip transfer matrix. Theorem~\ref{thm:pairwise}: the splitting projection on $K_4$ minus an edge, the path and binary-tree projections, the minor gadgets and the elimination-forest recursion. The drawing of Appendix~\ref{app:scale40} was checked by hand only.

\end{document}